\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={A free group of isometries whose averages have fixed points},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\ZZ}{\mathbb Z}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\cS}{\mathcal S}
\newcommand{\cL}{\mathcal L}
\newcommand{\La}{\Lambda}
\newcommand{\om}{\omega}
\newcommand{\Om}{\Omega}
\newcommand{\eps}{\varepsilon}
\newcommand{\1}{\mathbf 1}
\newcommand{\dF}{\partial F}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\supp}{supp}

\begin{document}
\title[Averages of a free group of isometries]{A free group of isometries whose averages have fixed points}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 29, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the arguments, proofs, code and \LaTeX{} source under the contributor's supervision.
A first example of this kind, with a longer proof and a displacement of at least $1/64$, comes from AI-assisted notes of the same project dated December 21, 2026.
Anthropic's Claude developed the proofs and the results on subgroups, prepared the initial code, searched the literature and drafted the paper.
OpenAI Codex revised the arguments, obtained the sharp exponential rate, the description of the pointwise closure and the Gaussian estimate, and extended the tests and the partial Lean verification.
The proofs have not been independently refereed.}

\begin{abstract}
    We construct an action of the free group $F$ on two generators by isometries of a weakly compact convex set $C$ in $L^1[0,1]$ with two opposite properties.
    Let $\mathcal S$ be the smallest family of maps of $C$ which contains the action and is closed under composition and countable convex combinations.
    Every map in $\mathcal S$ has a fixed point in each nonempty closed convex set which it leaves invariant.
    Yet after $n$ steps of the simple random walk the mean displacement of every point is at least $(1-(\sqrt3/2)^n)\operatorname{diam}C$.
    The exponential rate is best possible.
    We describe the pointwise norm closure of the action, which contains isometries without fixed points.
    The set $C$ consists of increasing functions, and the action comes from a permutation action of $F$ on a countable set.
    For all actions obtained in this way we describe common fixed points of subgroups by finite orbits, and common approximate fixed points by almost invariant vectors.
    With an action due to Olshanskii this gives an example in which every finitely generated subgroup of infinite index has common fixed points and $F$ has none.
\end{abstract}

\subjclass[2020]{Primary 47H10; Secondary 20B07, 20E05, 46E30, 47H09, 60G50}
\keywords{Nonexpansive map, common fixed point, free group, convex combination, isometry, weakly compact convex set, stationary measure}
\maketitle

\section{Introduction}

Let $C$ be a nonempty weakly compact convex subset of a Banach space.
A map $S\colon C\to C$ is nonexpansive if $\|Sf-Sg\|\le\|f-g\|$ for all $f,g\in C$.
Bruck \cite[Theorem 1]{Br1974} proved that a commuting family of nonexpansive maps of $C$ has a common fixed point if $C$ has the fixed point property and the conditional fixed point property.
The first property says that every nonexpansive map $S\colon C\to C$ has a fixed point.
The second one says that every such map which has a fixed point in $C$ has one in each nonempty closed convex $S$-invariant subset of $C$.
Bruck asked whether commuting families can be replaced by left reversible semigroups \cite[Remark 3]{Br1974}.
All groups are left reversible, and to our knowledge the question is open even for groups.
It has a positive answer under various geometric assumptions, see \cite{Go2026Bruck} and the references there.

The hypotheses concern all nonexpansive maps of $C$.
For an action of a group it is natural to look first at the maps which can be built from the action itself, namely at convex combinations and compositions.
In a strictly convex space a fixed point of the average $\frac12(S+T)$ is a common fixed point of $S$ and $T$ if there is any common fixed point.
We ask whether fixed points of all such averages can replace the hypotheses on $C$.
We show that they cannot, even in a very strong sense.

\subsection{The main example}
Let $F$ be the free group with the free generators $a$ and $b$.
For an action $w\mapsto T_w$ of $F$ on $C$ let $\cS$ be the smallest set of maps $C\to C$ such that
\begin{enumerate}
    \item[(i)] $T_w\in\cS$ for every $w\in F$, and $S\circ S'\in\cS$ whenever $S,S'\in\cS$,
    \item[(ii)] $\sum_ip_iS_i\in\cS$ for every sequence $S_i\in\cS$ and all numbers $p_i\ge0$ with $\sum_ip_i=1$.
\end{enumerate}
Let $\mu$ be the uniform probability on $\{a,a^{-1},b,b^{-1}\}$ and let $\mu^{*n}$ be its convolution powers, that is, the distribution of the simple random walk on $F$ after $n$ steps.
We put
$$
    \rho=\frac{\sqrt3}2 .
$$

\begin{theorem}\label{thm:main}
    There are a weakly compact convex set $C\subset L^1[0,1]$ with $\diam C=\frac12$ and a faithful action of $F$ on $C$ by surjective isometries $T_w$ with the following properties.
    \begin{enumerate}
        \item[(a)] Every $S\in\cS$ has a fixed point in each nonempty closed convex set $M\subset C$ with $S(M)\subset M$.
        \item[(b)] For all $f\in C$ and $n\ge1$
        $$
            \sum_{w\in F}\mu^{*n}(w)\|T_wf-f\|\ge(1-\rho^n)\diam C .
        $$
        \item[(c)] There is a point $c\in C$ such that for all $f\in C$, $g\in F$ and $n\ge1$
        $$
            \Big\|\sum_{w\in F}\mu^{*n}(w)T_{gw}f-c\Big\|\le\frac{\rho^n}2 .
        $$
        \item[(d)] The closure of $\{T_w:w\in F\}$ for pointwise norm convergence is isomorphic as a monoid to the set of all injections of a countably infinite set into itself.
        It contains a surjective isometry of $C$ without fixed points.
    \end{enumerate}
\end{theorem}

For $n=1$ part (b) says that each point of $C$ is moved by $T_a$ or by $T_b$ by at least $(2-\sqrt3)/4>1/15$, since an isometry and its inverse move each point the same distance.
For large $n$ it says that each point is moved by almost the diameter of $C$, on average over the words of the random walk.
Thus there are no common approximate fixed points.
By (c) the averages over the orbits converge to the same point $c$, uniformly and exponentially fast, although $c$ is moved by both generators.
The base $\rho$ cannot be decreased in (b) for any action on a bounded set of positive diameter, even with a constant factor before $\rho^n$.
For our action it cannot be decreased in (c) either.
We prove both assertions in Section~\ref{sec:main}.

By \cite[Theorem 2]{Br1973} part (a) implies that the set $\Fix S$ is a nonexpansive retract of $C$ for each $S\in\cS$.
This holds in particular for all maps $T_w$ and $\frac12(T_a+T_b)$.
In the case of a commuting family Bruck composes such retractions with maps of the family.
These composed maps need not belong to $\cS$.
Part (d) shows where the hypotheses of his theorem fail in our example.
The set $C$ does not have the fixed point property, and a map without fixed points is a pointwise limit of maps $T_w$.
The conditional fixed point property fails as well, see Remark \ref{rem:cfpp}.
So the theorem is not a counterexample to Bruck's question.
It shows that a positive answer for free groups must use the hypotheses for maps outside of $\cS$.

Isometries of weakly compact convex sets without fixed points exist in $L^1$ by the example of Alspach \cite{Al1981}.
Schechtman \cite{Sc1982} constructed finite and infinite commuting families of nonexpansive maps on such sets which have no common fixed point, although every proper finite subfamily has one.
In \cite[Theorem 1.1]{Bo2026Comm} there are two commuting isometric embeddings $S,T$ of a weakly compact convex set such that $\|Sf-Tf\|$ is the diameter of the set for every $f$.
Their average $\frac12(S+T)$ is constant, but for a suitable choice of $S$ some closed convex invariant set contains no fixed point of $S$ \cite[Remark 2.1]{Bo2026Comm}.
On sets with normal structure, any group of surjective isometries has a common fixed point by the theorem of Brodskii and Milman \cite{BrMi1948}.

\subsection{Permutation actions}
The set $C$ and the isometries come from a general construction.
Let a countable group $G$ act on a countably infinite set $I$ and let $o\in I$.
Let $\Om=[0,1]^I$ carry the product of Lebesgue measures.
We take for $C$ the set of all functions on $\Om$ with values in $[0,1]$ which do not depend on the coordinate $\om_o$, are increasing in all other coordinates and have the integral $\frac12$.
The region under the graph of such a function is, after a reflection, an increasing subset of $\Om$ of measure $\frac12$.
The group permutes these sets, and this gives an action of $G$ on $C$ by surjective isometries.
The details are in Section \ref{sec:perm}.
For this action we have the following dictionary.

\begin{theorem}\label{thm:dictionary}
    Let $\La$ be a subgroup of $G$.
    \begin{enumerate}
        \item[(a)] $\La$ has a common fixed point in $C$ if and only if it has a finite orbit in $I$.
        \item[(b)] $\La$ has a common fixed point in every nonempty closed convex $\La$-invariant subset of $C$ if and only if the orbit $\La o$ is finite.
        \item[(c)] For a nonempty finite set $E\subset G$ put
        $$
            d_E=\inf_{f\in C}\max_{g\in E}\|T_gf-f\|_1,\qquad
            \kappa_E=\inf_{\|\varphi\|_2=1}\max_{g\in E}\|g\varphi-\varphi\|_2
        $$
        with $\varphi\in\ell^2(I)$.
        Then
        $$
            \frac{\kappa_E^2}4\le d_E\le\frac2\pi\arcsin\frac{\kappa_E}2\le\frac{\kappa_E}2 .
        $$
        In particular, $d_E=0$ if and only if $\kappa_E=0$.
    \end{enumerate}
\end{theorem}

Another way to give fixed points to many maps in $\cS$ is to require common fixed points of large subgroups.
Olshanskii \cite[Corollary 1.2]{Ol2015} constructed a highly transitive action of $F$ on an infinite set such that each finitely generated subgroup of infinite index has only finite orbits.
This gives another example, and it also shows a limitation.

\begin{theorem}\label{thm:subgroups}
    \begin{enumerate}
        \item[(a)] There are a weakly compact convex set $C\subset L^1[0,1]$ and an action of $F$ on $C$ by surjective isometries without common fixed points such that every finitely generated subgroup $\La$ of infinite index in $F$ has a common fixed point in each nonempty closed convex $\La$-invariant subset of $C$.
        \item[(b)] Let $C$ and $T_w$ come from an action of $F$ on $I$ as above.
        If every finitely generated subgroup of infinite index has a common fixed point in $C$, then
        $$
            \inf_{f\in C}\max\{\|T_af-f\|,\|T_bf-f\|\}=0 .
        $$
    \end{enumerate}
\end{theorem}

Hence within this construction the uniform displacement in Theorem \ref{thm:main}(b) forces some finitely generated subgroup of infinite index to be without common fixed points.
Nevertheless, by Theorem \ref{thm:main}(a) all convex combinations of its elements have fixed points.

\subsection{Outline of the proof}
A map $S\in\cS$ is given by a tree of operations, and each branch of the tree has a word as its label.
Let $\La$ be the group generated by the labels.
If $\La o$ is finite, then a strictly concave function on $C$ increases under $S$, and its maximum point is fixed.
This is the case for cyclic $\La$ if all elements of $F$ have only finite cycles in $I$.
If $\La$ is not cyclic, we show that approximate fixed points of $S$ have norm convergent subsequences.
The increasing sets which belong to the approximate fixed points converge weakly to a function $h$ with values in $[0,1]$.
At infinity the action on $I$ looks like the action of $F$ on a tree, and on the set $\{0<h<1\}$ the part of the sets which is lost in the limit defines random measures on the boundary of $F$.
Their distribution is stationary for a random walk on $\La$, hence these measures are point masses.
Finally, the correlation inequality of Harris shows that the set $\{0<h<1\}$ is null.
Sections \ref{sec:trees}--\ref{sec:boundary} contain these arguments, and in Section \ref{sec:action} we construct the action on $I$.

\section{Isometries from permutations}\label{sec:perm}

\subsection{Increasing functions}
Let $I$ be a countably infinite set and let $\Om=[0,1]^I$ with the product $\PP$ of Lebesgue measures.
We write $\om_j$ for the coordinates, $\om_A=(\om_j)_{j\in A}$, and $\EE(z\mid\om_A)$ for conditional expectations.
A bounded measurable function $z$ on $\Om$ is called \emph{increasing} if for each finite $A\subset I$ the function $\EE(z\mid\om_A)$ has a version which is nondecreasing in each coordinate.
For any fixed bound, this condition defines a closed convex subset of the corresponding ball of $L^2(\Om)$ with the pointwise bound imposed.
Indeed, for each finite $A$ the conditional expectations converge in $L^2$ under norm convergence, and the limsup of uniformly bounded increasing versions along an almost everywhere convergent subsequence is an increasing version of the limit.
If $A_n$ are finite sets which increase to $I$, then $\EE(z\mid\om_{A_n})\to z$ almost everywhere.
Thus a bounded function is increasing if and only if it is an $L^1$ limit of uniformly bounded increasing functions of finitely many variables.
In particular, minima, maxima and products of bounded nonnegative increasing functions are increasing.
Also $\1_{\{z>t\}}$ is increasing for each real $t$ if $z$ is.
It is the limit of $\1_{\{\EE(z\mid\om_{A_n})>t\}}$ if $\PP(z=t)=0$, and the remaining $t$ are limits from the right of such numbers.
We use the product form of Harris' inequality \cite{Ha1960},
\begin{equation}\label{eq:harris}
    \int zz'\,d\PP\ge\int z\,d\PP\int z'\,d\PP
\end{equation}
for bounded increasing functions.
For one coordinate this follows by integrating the nonnegative product $(z(x)-z(y))(z'(x)-z'(y))$ over two independent copies.
Conditioning on one coordinate at a time gives the finite product case, and the approximation above gives the general one.

Fix $o\in I$, let $\Om'=[0,1]^{I\setminus\{o\}}$ and let $E_o$ denote the integration over the variable $\om_o$.
Let $C$ be the set of all increasing functions $f$ on $\Om'$ with $0\le f\le1$ and $\int f=\frac12$, considered as a subset of $L^1(\Om)$.
It is convex, closed and bounded in $L^2(\Om)$, so it is weakly compact in $L^2(\Om)$ and in $L^1(\Om)$.
The space $L^1(\Om)$ is isometric to $L^1[0,1]$.
For $f\in C$ let
$$
    H_f=\1_{\{\om_o+f>1\}} .
$$
This is an increasing indicator with the integral $\frac12$, and $E_oH_f=f$.
Conversely, if $H$ is an increasing indicator with the integral $\frac12$, then for almost all values of the other coordinates it is in the variable $\om_o$ the indicator of an interval with the right end $1$.
So $H=H_f$ for $f=E_oH\in C$.
On each line parallel to the axis $o$ two such intervals are nested, and therefore
\begin{equation}\label{eq:isom}
    \|H_f-H_g\|_1=\|f-g\|_1\qquad(f,g\in C).
\end{equation}

Let a countable group $G$ act on $I$.
For a function $z$ on $\Om$ let $U_gz(\om)=z((\om_{gj})_{j\in I})$, so that $U_g\om_j=\om_{gj}$ and $U_gU_h=U_{gh}$.
We define
$$
    T_gf=E_oU_gH_f\qquad(g\in G,\ f\in C).
$$
Since $U_gH_f$ is an increasing indicator with the integral $\frac12$, we have $T_gf\in C$ and
\begin{equation}\label{eq:lift}
    H_{T_gf}=U_gH_f .
\end{equation}
So $T_gT_h=T_{gh}$, and by \eqref{eq:isom} the maps $T_g$ are surjective isometries of $C$.
For all $f,g\in C$ we have by \eqref{eq:isom} and \eqref{eq:harris}
$$
    \|f-g\|_1=1-2\int H_fH_g\,d\PP\le\frac12 .
$$
The constant $c=\frac12$ belongs to $C$, and $H_c=\1_{\{\om_o>1/2\}}$.
If $go\ne o$, then $\|T_gc-c\|_1=\frac12$.
In fact $\diam C=\frac12$ independently of the action.
Write $c_j=E_o\1_{\{\om_j>1/2\}}$ for $j\in I$.
Then $c_o=c$, $T_gc_j=c_{gj}$, and $\|c_i-c_j\|_1=1/2$ for $i\ne j$ by independence.

\subsection{Correlations}
For a finite set $A\subset I$ let $L_A$ be the closed linear span in $L^2(\Om)$ of the products $\prod_{j\in A}a_j(\om_j)$ with $a_j\in L^2[0,1]$ and $\int_0^1a_j=0$, where $L_\emptyset$ consists of the constants.
The space $L^2(\Om)$ is the orthogonal sum of all $L_A$.
We write $u_A$ for the component of $u$ in $L_A$.
We have $U_gL_A=L_{gA}$, the operator $E_o$ is the projection onto the sum of $L_A$ with $o\notin A$, and $\EE(\,\cdot\mid\om_B)$ is the projection onto the sum of $L_A$ with $A\subset B$.
The group acts on $\ell^2(I)$ by $(g\varphi)(j)=\varphi(g^{-1}j)$.

\begin{lemma}\label{lem:correlation}
    For $u\in L^2(\Om)$ with $\int u=0$ let $p_u(j)=\sum_{A\ni j}\|u_A\|_2^2/|A|$.
    Then $\sum_jp_u(j)=\|u\|_2^2$ and for all such $u,u'$ and $g\in G$
    $$
        |\langle U_gu,u'\rangle|\le\langle g\sqrt{p_u},\sqrt{p_{u'}}\rangle .
    $$
\end{lemma}

\begin{proof}
    The first assertion is clear.
    The left side is at most
    $$
        \sum_A\|u_{g^{-1}A}\|_2\|u'_A\|_2=\sum_{j\in I}\sum_{A\ni j}\frac{\|u_{g^{-1}A}\|_2}{\sqrt{|A|}}\cdot\frac{\|u'_A\|_2}{\sqrt{|A|}} .
    $$
    By the Cauchy--Schwarz inequality the inner sum is at most
    $$
        \sqrt{p_u(g^{-1}j)}\,\sqrt{p_{u'}(j)} .
    $$
\end{proof}

For a probability $\nu$ on $G$ let $N_\nu$ be the operator $\sum_g\nu(g)g$ on $\ell^2(I)$.

\begin{proposition}\label{prop:gap}
    For every probability $\nu$ on $G$, every $f\in C$ and $g\in G$ we have
    $$
        \sum_{h\in G}\nu(h)\|T_hf-f\|_1\ge\tfrac12\big(1-\|N_\nu\|\big),\qquad
        \Big\|\sum_{h\in G}\nu(h)T_{gh}f-\tfrac12\Big\|_1\le\tfrac12\|N_\nu\| .
    $$
\end{proposition}

\begin{proof}
    Let $u=2H_f-1$.
    This function has the values $\pm1$ and the integral $0$.
    By \eqref{eq:isom} and \eqref{eq:lift}
    \begin{equation}\label{eq:displacement}
        \|T_hf-f\|_1=\|U_hH_f-H_f\|_2^2=\tfrac14\|U_hu-u\|_2^2=\tfrac12\big(1-\langle U_hu,u\rangle\big).
    \end{equation}
    Lemma \ref{lem:correlation} shows that the norm of $\sum_h\nu(h)U_h$ on the orthogonal complement of constants is at most $\|N_\nu\|$.
    This gives the first inequality.
    For the second one, the function in the norm is $\frac12E_oU_g\sum_h\nu(h)U_hu$, and $\|u\|_2=1$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:dictionary}\textup{(a),(c)}]
    (a) If $O$ is a finite orbit of $\La$, then the set $\{\sum_{j\in O}\om_j>|O|/2\}$ is increasing, has the measure $\frac12$ and is invariant under $U_g$, $g\in\La$.
    It corresponds to a common fixed point by \eqref{eq:lift}.
    Conversely, if $f$ is a common fixed point, then $H=H_f$ satisfies $U_gH=H$ for $g\in\La$, and thus $\|H_{gA}\|_2=\|H_A\|_2$ for all $A$.
    Since $H$ is not constant, some $A\ne\emptyset$ has $H_A\ne0$.
    The orbit of $A$ is finite because $\sum_A\|H_A\|_2^2<\infty$, and the union of this orbit is a finite invariant subset of $I$.

    (c) If $f\in C$ has $\|T_gf-f\|_1\le\eps$ for $g\in E$, then \eqref{eq:displacement} and Lemma \ref{lem:correlation} give $\langle g\varphi,\varphi\rangle\ge1-2\eps$ for the unit vector $\varphi=\sqrt{p_u}$, and $\|g\varphi-\varphi\|^2\le4\eps$.
    This gives the lower bound on $d_E$.
    For the reverse estimate it suffices to use nonnegative finitely supported unit vectors $\varphi$, by taking absolute values and then approximating in $\ell^2$.
    Let $Z_j$ be the standard normal quantile at $\om_j$, defined almost everywhere.
    The event $\{X>0\}$ for $X=\sum_j\varphi(j)Z_j$ is increasing and has probability $1/2$.
    Take $f\in C$ with $H_f=\1_{\{X>0\}}$.
    The two Gaussian linear forms $X$ and $U_gX$ have unit coefficient vectors $\varphi$ and $g\varphi$.
    On their span the standard Gaussian is rotation invariant, and the two sectors where the signs differ have total angle twice the angle between the vectors.
    Thus, also for identical vectors,
    $$
        \|T_gf-f\|_1
        =\frac1\pi\arccos\langle g\varphi,\varphi\rangle
        =\frac2\pi\arcsin\frac{\|g\varphi-\varphi\|_2}2 .
    $$
    Take the maximum over $E$ and then the infimum over $\varphi$.
    The last inequality follows from the convexity of $\arcsin$ on $[0,1]$.
\end{proof}

\section{Trees of operations and a strictly concave function}\label{sec:trees}

From now on $\cS$ denotes the family from the introduction for the action $T_g$ of a countable group $G$ on $C$.
Each map $S\in\cS$ can be described by a countable rooted tree $\mathcal T$ without infinite branches.
Every node $v$ which is not a leaf has edges $e$ to its children $v_e$, with weights $p_e>0$ of the sum $1$ and with labels $g_e\in G$.
For $f\in C$ we put $f_v=f$ at the leaves and
\begin{equation}\label{eq:tree}
    f_v=\sum_ep_eT_{g_e}f_{v_e}
\end{equation}
at the other nodes.
This is well defined because there are no infinite branches, and the value at the root is $Sf$.
The map $T_g$ corresponds to a tree with one edge.
For a composition $S\circ S'$ we attach a copy of the tree of $S'$ at every leaf of the tree of $S$, and for a countable convex combination we join the trees to a new root by edges with the label $1$.

A random branch starts at the root and chooses each edge $e$ with the probability $p_e$.
It ends at a leaf.
Let $\pi_v>0$ be the probability that it passes through $v$.
The label of a branch with the edges $e_1,\dots,e_k$ is $g_{e_1}g_{e_2}\cdots g_{e_k}$.
Let $q$ be the distribution of the label of the random branch.
The subgroup $\La$ generated by the support of $q$ is called the \emph{label group} of the tree.
We often use induction from the leaves to the root.
It is allowed, because a nonempty set of nodes in which every node has a child in the set would contain an infinite branch.

\begin{proposition}\label{prop:concave}
    Let $S\in\cS$ be given by a tree with the label group $\La$.
    If the orbit $\La o$ is finite, then $S$ has a fixed point in every nonempty closed convex set $M\subset C$ with $S(M)\subset M$.
\end{proposition}

\begin{proof}
    For a finite set $B\subset I$ and $f\in C$ let $\Phi_B(f)=\sum_{j\in B}\int\om_jH_f\,d\PP$.
    If $j\ne o$, then the corresponding summand is $\int\om_jf\,d\PP$.
    For $j=o$ it is $\int(f-\frac12f^2)\,d\PP$.
    So $\Phi_B$ is concave and continuous on $C$, and it is strictly concave if $o\in B$.
    By \eqref{eq:lift} we have $\Phi_B(T_gf)=\sum_{j\in B}\int U_g^{-1}\om_jH_f\,d\PP=\Phi_{g^{-1}B}(f)$.
    Concavity and induction from the leaves to the root give
    $$
        \Phi_B(Sf)\ge\sum_{g\in G}q(g)\Phi_{g^{-1}B}(f) .
    $$
    For $B=\La o$ we get $\Phi_B(Sf)\ge\Phi_B(f)$.
    Since $\Phi_B$ is weakly upper semicontinuous and strictly concave, it has exactly one maximum point in the weakly compact convex set $M$.
    This point is fixed by $S$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:dictionary}\textup{(b)}]
    Let $\La o$ be finite, let $B=\La o$ and let $M$ be a nonempty closed convex $\La$-invariant set.
    Then $\Phi_B(T_gf)=\Phi_B(f)$ for $g\in\La$, so the only maximum point of $\Phi_B$ in $M$ is fixed by all $T_g$, $g\in\La$.
    If $\La o$ is infinite, let $M$ be the set of all $f\in C$ which depend only on the coordinates $\om_j$ with $j\in\La o\setminus\{o\}$.
    It contains the constant $\frac12$ and it is closed, convex and $\La$-invariant.
    If $f\in M$ were a common fixed point, then $H_f$ would be an invariant function of the coordinates from $\La o$.
    As in the proof of (a), $\La$ would have a finite nonempty invariant subset of $\La o$, which is impossible.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:subgroups}]
    (a) Take the action from \cite[Corollary 1.2]{Ol2015}, any $o\in I$ and the corresponding set $C$.
    All orbits of a finitely generated subgroup of infinite index are finite, and Theorem \ref{thm:dictionary}(b) applies.
    The group $F$ has only one orbit, which is infinite, so it has no common fixed point by Theorem \ref{thm:dictionary}(a).

    (b) For $n\ge1$ the subgroup $\La_n$ generated by $b^{-i}ab^i$, $0\le i\le n$, has infinite index, because it is contained in the kernel of the homomorphism $F\to\ZZ$ with $a\mapsto0$ and $b\mapsto1$.
    By Theorem \ref{thm:dictionary}(a) it has a finite orbit $\La_nj$.
    Let $A_i=b^i\La_nj$ for $0\le i\le n+1$.
    These sets have the same number $m$ of elements.
    We have $bA_i=A_{i+1}$, and $aA_i=b^i(b^{-i}ab^i)\La_nj=A_i$ if $i\le n$.
    Hence the function $\psi=\sum_{i=0}^n\1_{A_i}$ satisfies $a\psi=\psi$ and $\|b\psi-\psi\|_1\le2m$, while $\|\psi\|_1=(n+1)m$.
    For the unit vector $\varphi=\sqrt{\psi/\|\psi\|_1}$ in $\ell^2(I)$ we get $a\varphi=\varphi$ and
    $$
        \|b\varphi-\varphi\|_2^2\le\frac{\|b\psi-\psi\|_1}{\|\psi\|_1}\le\frac2{n+1} .
    $$
    The assertion follows from Theorem \ref{thm:dictionary}(c).
\end{proof}

\section{Approximate fixed points}\label{sec:approx}

Let $S\in\cS$ be given by a tree as in Section \ref{sec:trees}, and let $f_n\in C$ satisfy $\|Sf_n-f_n\|_1\to0$.
Let $f_{v,n}$ be the values at the nodes for $f=f_n$, and let $H_{v,n}=H_{f_{v,n}}$.
After passing to a subsequence, $H_{v,n}$ converges weakly in $L^2(\Om)$ to a function $h_v$ for every node $v$.
The functions $h_v$ are increasing and $0\le h_v\le1$.
At all leaves $h_v$ is the same function $h$, the weak limit of $H_{f_n}$.
At the root we have the same limit, because $\|H_{Sf_n}-H_{f_n}\|_1\to0$ by \eqref{eq:isom}.
For a family $z=(z_v)$ of bounded functions and a node $v$ which is not a leaf we write
$$
    P_vz=\sum_ep_eU_{g_e}z_{v_e} .
$$
Thus \eqref{eq:tree} says that $E_oP_vH_{\cdot,n}=E_oH_{v,n}$.

\begin{lemma}\label{lem:levels}
    All functions $h_v$ have the same distribution.
    For every node $v$ which is not a leaf and every bounded Borel function $\phi$ on $[0,1]$
    \begin{align}
        E_oP_v\phi(h)&=E_o\phi(h_v),\label{eq:levels}\\
        \|E_oP_v(\phi(h)H_{\cdot,n})-E_o(\phi(h_v)H_{v,n})\|_1&\to0 .\label{eq:mixed}
    \end{align}
\end{lemma}

Here $\phi(h)$ denotes the family of the functions $\phi(h_v)$.

\begin{proof}
    Let $n_1,\dots,n_l$ be indices and let $Z_v=\prod_iH_{v,n_i}$.
    The product of indicators of intervals with the right end $1$ is the indicator of the shortest one.
    Hence $E_oZ_v=\min_if_{v,n_i}$, and $E_oP_vZ\le E_oP_vH_{\cdot,n_i}=f_{v,n_i}$ for each $i$.
    So the function $E_oZ_v-E_oP_vZ$ is nonnegative.
    Let $d_v$ be its integral.
    Then $\int Z_v=\sum_ep_e\int Z_{v_e}+d_v$.
    Stopping the recursion at depth $m$ gives the sum of $\pi_vd_v$ up to depth $m-1$ and the expected integral at the stopping node.
    The probability of not yet reaching a leaf tends to zero, since there is no infinite branch.
    Thus the integral at the root equals the common integral at the leaves plus $\sum_v\pi_vd_v$.
    The two integrals differ by at most $\delta=\sum_i\|Sf_{n_i}-f_{n_i}\|_1$, and therefore
    \begin{equation}\label{eq:lattice}
        \|E_oP_vZ-E_oZ_v\|_1\le\delta/\pi_v .
    \end{equation}
    Now let $n_l\to\infty$, then $n_{l-1}\to\infty$ and so on.
    In each step all other factors are fixed and uniformly bounded.
    Thus the products converge weakly in $L^2$, the tails of the sums over children are bounded by the corresponding sums of the weights, and we use weak lower semicontinuity of the $L^1$ norm on $L^2$.
    This gives \eqref{eq:levels} for $\phi(t)=t^l$.
    If we do not pass to the limit with $n_1=n$, then we get \eqref{eq:mixed} for $\phi(t)=t^{l-1}$ with the bound $\|Sf_n-f_n\|_1/\pi_v$.
    So \eqref{eq:levels} and \eqref{eq:mixed} hold for polynomials.
    Approximate continuous functions uniformly by polynomials and then use the bounded monotone class theorem to obtain \eqref{eq:levels} for bounded Borel functions.
    Integrating it and using induction from the leaves we see that $\int\phi(h_v)\,d\PP$ does not depend on $v$.
    Finally, if we replace $\phi$ by a polynomial $\phi'$ in \eqref{eq:mixed}, then both terms change in $L^1$ at most by $\int|\phi-\phi'|(h)\,d\PP$, and this can be made arbitrarily small.
\end{proof}

Let $k_{v,n}=H_{v,n}-h_v$.
These functions converge weakly to $0$ and $|k_{v,n}|\le1$.
Since $H_{v,n}^2=H_{v,n}$, the squares $k_{v,n}^2$ converge weakly to $h_v(1-h_v)$.
We show that the function $k_{v,n}$ at a node and the functions $U_{g_e}k_{v_e,n}$ from its children take almost the same values on the corresponding level sets.
Fix an integer $N\ge1$ and divide $[0,1]$ into $N$ intervals $J_1,\dots,J_N$ of length $1/N$.
For a node $v$ let
$$
    B_{v,i}=\{h_v\in J_i\},\qquad r_i=E_o\1_{B_{v,i}},\qquad y_{i,n}=\frac{E_o(\1_{B_{v,i}}k_{v,n})}{r_i},
$$
where $y_{i,n}=0$ if $r_i=0$.
The functions $r_i$ and $y_{i,n}$ depend on $v$ and do not depend on $\om_o$.
By \eqref{eq:levels} we have $r_i=\sum_ep_eE_o\1_{U_{g_e}B_{v_e,i}}$, where $U_gB$ denotes the set with the indicator $U_g\1_B$.

\begin{lemma}\label{lem:matching}
    For every node $v$ which is not a leaf
    \begin{align*}
        \limsup_{n\to\infty}\sum_i\|\1_{B_{v,i}}(k_{v,n}-y_{i,n})\|_2^2&\le\frac2N,\\
        \limsup_{n\to\infty}\sum_ep_e\sum_i\|\1_{U_{g_e}B_{v_e,i}}(U_{g_e}k_{v_e,n}-y_{i,n})\|_2^2&\le\frac2N .
    \end{align*}
\end{lemma}

\begin{proof}
    Consider a line parallel to the axis $o$ and the section of $B_{v,i}$ by it, of length $r_i>0$.
    The integral of $(k_{v,n}-y_{i,n})^2$ over this section is
    $$
        \frac1{r_i}\iint_{x<x'}\big(k_{v,n}(x')-k_{v,n}(x)\big)^2\,dx\,dx',
    $$
    where $x,x'$ are points of the section.
    We have $k_{v,n}=H_{v,n}-h_v$, the function $H_{v,n}$ is a nondecreasing indicator on the line, and $|h_v(x')-h_v(x)|\le1/N$.
    So the integrand is at most $2(H_{v,n}(x')-H_{v,n}(x))+2/N^2$.
    After integration over all lines we can pass to the weak limit, because $r_i^{-1}\int\1_{\{x<x'\}}\,dx\le1$ and similarly for $x'$.
    In the limit $H_{v,n}$ is replaced by $h_v$, and the total is at most $\sum_i\int r_i(1/N+1/N^2)\,d\PP\le2/N$.

    Now we expand the squares in the second sum.
    By Lemma \ref{lem:levels} the numbers $\int k_{v_e,n}^2$ and $\int k_{v,n}^2$ have the same limit $\int h(1-h)$, so the first terms give $\int k_{v,n}^2+o(1)$.
    By \eqref{eq:mixed} and \eqref{eq:levels} with $\phi=\1_{J_i}$ and $\phi(t)=t\1_{J_i}(t)$ we have
    $$
        \sum_ep_eE_o\big(\1_{U_{g_e}B_{v_e,i}}U_{g_e}k_{v_e,n}\big)=E_o(\1_{B_{v,i}}k_{v,n})+o(1)=r_iy_{i,n}+o(1)
    $$
    in $L^1$.
    We multiply this by $y_{i,n}$, which does not depend on $\om_o$ and is bounded by $1$.
    Hence the mixed terms give $-2\sum_i\int r_iy_{i,n}^2+o(1)$, and the last terms are exactly $\sum_i\int r_iy_{i,n}^2$.
    The second sum is therefore equal to $\int k_{v,n}^2-\sum_i\int r_iy_{i,n}^2+o(1)$.
    This is the first sum up to $o(1)$.
\end{proof}

\section{Measures on the boundary}\label{sec:boundary}

In this section $G=F$.
The boundary $\dF$ is the compact space of infinite reduced words, on which $F$ acts by left multiplication and reduction.
Its clopen sets are finite unions of cylinders, that is, of sets of words with a given finite beginning.
The norm $\|\cdot\|$ of measures on $\dF$ is the total variation.
We assume that $F$ acts transitively on $I$ and that there are probability measures $m_j$ on $\dF$, $j\in I$, such that
\begin{equation}\label{eq:boundary}
    \|m_{wj}-wm_j\|\to0\qquad(j\to\infty)
\end{equation}
for every $w\in F$.
Here $j\to\infty$ means that $j$ leaves every finite set.

\begin{proposition}\label{prop:compact}
    Assume \eqref{eq:boundary} and let $S\in\cS$ be given by a tree with a noncyclic label group $\La$.
    If $f_n\in C$ and $\|Sf_n-f_n\|_1\to0$, then $f_n$ has a norm convergent subsequence.
\end{proposition}

The proof occupies the rest of this section.

\subsection{Localization of functions}
Let $b_j-1$ be the distance from $o$ to $j$ in the graph on $I$ with the edges between $i$ and $si$ for $s\in\{a,b\}$.
For a finite nonempty $A\subset I$ let
$$
    m_A=\frac{\sum_{j\in A}b_jm_j}{\sum_{j\in A}b_j},
$$
and let $m_\emptyset=m_o$.
We write $A\to\infty$ if $\max_{j\in A}b_j\to\infty$.
Then for every $w\in F$ and every finite $B\subset I$
\begin{equation}\label{eq:sets}
    \|m_{wA}-wm_A\|\to0,\qquad\|m_{A\setminus B}-m_A\|\to0\qquad(A\to\infty).
\end{equation}
Indeed, for each $R$ the elements $j\in A$ with $b_j\le R$ belong to a fixed finite set, and their share in the sum $\sum_{j\in A}b_j$ tends to $0$.
For the other elements the relative change of the weight is at most $|b_{wj}-b_j|/b_j\le|w|/R$, and we can use \eqref{eq:boundary}.

For a clopen set $Q\subset\dF$ let $M_Q$ be the operator on $L^2(\Om)$ which multiplies the component in $L_A$ by $m_A(Q)$.
It is positive and selfadjoint, $\|M_Q\|\le1$, it commutes with all conditional expectations $\EE(\,\cdot\mid\om_B)$ and with $E_o$, and $M_Q+M_{\dF\setminus Q}$ is the identity.
We call a sequence of real functions $z_n$ on $\Om$ with $|z_n|\le1$ \emph{null} if $\|\EE(z_n\mid\om_B)\|_2\to0$ for every finite $B\subset I$.
If $z_n$ is null, then so are $U_wz_n$ and $E_oz_n$, and so is $\theta z_n$ for each fixed measurable function $\theta$ with $|\theta|\le1$.
The last property is clear if $\theta$ depends on finitely many coordinates, and the general case follows by approximation in $L^2$.

\begin{lemma}\label{lem:multiplier}
    Let $z_n$ be null.
    Then for all clopen $Q$, all $w\in F$ and every bounded function $\theta$ of finitely many coordinates
    $$
        \|M_QU_wz_n-U_wM_{w^{-1}Q}z_n\|_2\to0,\qquad\|M_Q(\theta z_n)-\theta M_Qz_n\|_2\to0 .
    $$
\end{lemma}

\begin{proof}
    An operator which multiplies the component in $L_A$ by a bounded number $\kappa(A)$ with $\kappa(A)\to0$ for $A\to\infty$ maps null sequences to sequences which converge to $0$ in $L^2$.
    Indeed, only finitely many $A$ have $|\kappa(A)|>\eps$.
    In the first assertion the component in $L_A$ is mapped to $L_{wA}$ and the difference has the multiplier $m_{wA}(Q)-m_A(w^{-1}Q)$, so \eqref{eq:sets} applies.
    For the second assertion let $\theta$ depend on $\om_B$ and let $M'$ be the operator with the multiplier $m_{A\setminus B}(Q)$.
    It commutes with the multiplication by $\theta$.
    By \eqref{eq:sets} and the first remark, $(M_Q-M')z_n$ and $(M_Q-M')(\theta z_n)$ tend to $0$.
\end{proof}

Let $z_n$ be null.
After passing to a subsequence, for all clopen $Q$ the functions $z_nM_Qz_n$ converge weakly in $L^2(\Om)$.
We denote the limit by $\sigma^z(Q)$.
By Lemma \ref{lem:multiplier} and approximation in $L^2$ we have
\begin{equation}\label{eq:energy}
    \langle M_Q(\theta z_n),\theta z_n\rangle\to\int\theta^2\sigma^z(Q)\,d\PP
\end{equation}
for every bounded measurable $\theta$.
Hence $\sigma^z(Q)\ge0$ almost everywhere.
Clearly $\sigma^z(Q)$ is additive in $Q$, and $\sigma^z(\dF)$ is the weak limit of $z_n^2$.
There are countably many clopen sets, so positivity, finite additivity and the mass bound hold simultaneously outside one null set.
A disjoint clopen cover of a clopen set has only finitely many nonempty members by compactness.
Thus this set function extends uniquely to a Borel measure $\sigma^z_\om$ on $\dF$ of mass at most $1$.
We consider $\sigma^z$ as a random element of the compact space $\mathcal M$ of all Borel measures on $\dF$ with the mass at most $1$, with the weak topology.
The first part of Lemma \ref{lem:multiplier} gives
\begin{equation}\label{eq:equivariance}
    \sigma^{U_wz}_\om(Q)=U_w\big(\sigma^z(w^{-1}Q)\big)(\om),
\end{equation}
so the distribution of $\sigma^{U_wz}$ is the image of the distribution of $\sigma^z$ under $w$.
If the functions $z_n$ do not depend on $\om_o$, then neither does $\sigma^z$.

\begin{lemma}\label{lem:compare}
    Let $z^i_n$ and $\tilde z^i_n$, $i=1,2,\dots$, be null sequences for which the above limits exist, let $D_i\subset\Om$ be measurable and $p_i>0$ with $\sum_ip_i\PP(D_i)\le1$.
    If $\limsup_n\sum_ip_i\|\1_{D_i}(z^i_n-\tilde z^i_n)\|_2^2\le\eta$, then for every clopen $Q$
    $$
        \sum_ip_i\int_{D_i}|\sigma^{z^i}(Q)-\sigma^{\tilde z^i}(Q)|\,d\PP\le4\sqrt\eta .
    $$
\end{lemma}

\begin{proof}
    It suffices to consider finitely many $i$.
    Let $\theta_i$ be the indicator of the part of $D_i$ on which the difference is positive.
    By \eqref{eq:energy} the sum of the integrals over these parts is the limit of
    $$
        \sum_ip_i\big(\langle M_Q(\theta_iz^i_n),\theta_iz^i_n\rangle-\langle M_Q(\theta_i\tilde z^i_n),\theta_i\tilde z^i_n\rangle\big)
        \le2\sum_ip_i\|\1_{D_i}(z^i_n-\tilde z^i_n)\|_2\PP(D_i)^{1/2} .
    $$
    By the Cauchy--Schwarz inequality the upper limit is at most $2\sqrt\eta$.
    The parts on which the difference is negative are treated in the same way.
\end{proof}

\subsection{Stationarity}
We return to the functions $k_{v,n}=H_{v,n}-h_v$ from Section \ref{sec:approx}.
For a finite set $B$ the functions $\EE(H_{v,n}\mid\om_B)$ are nondecreasing in each of finitely many variables and bounded by $1$.
They form a compact set in $L^2$.
Indeed, the lower and upper step functions on the grid of mesh $1/m$ differ in $L^1$ by at most $|B|/m$, by telescoping in one coordinate at a time.
The values lie in $[0,1]$, so this gives total boundedness in $L^2$ as well.
Hence weak convergence implies $\EE(k_{v,n}\mid\om_B)\to0$ in $L^2$.
Thus the sequences $k_{v,n}$ are null.
The sequences $y_{i,n}$ are null as well.
On $\{r_i\ge\delta\}$ this follows from the above properties of null sequences, and $\PP(0<r_i<\delta)\to0$ for $\delta\to0$.
We pass to a subsequence such that all limits considered below exist.
Let $\sigma_v=\sigma^{k_v}$ and let $\cL_v$ be the distribution of $\sigma_v$ on $\mathcal M$.
At the root and at all leaves these distributions are equal to the distribution $\cL$ of $\sigma=\sigma^k$, where $k_n=H_{f_n}-h$, because the corresponding sequences differ by $o(1)$ in $L^2$.
We have
\begin{equation}\label{eq:mass}
    \sigma(\dF)=h(1-h).
\end{equation}

\begin{lemma}\label{lem:stationary}
    The distribution $\cL$ is $q$-stationary, that is, $\cL=\sum_{g\in F}q(g)\,g\cL$, where $q$ is the distribution of the label of the random branch.
\end{lemma}

\begin{proof}
    We show that $\cL_v=\sum_ep_e\,g_e\cL_{v_e}$ for each node $v$ which is not a leaf.
    The assertion follows from this by induction from the leaves to the root.
    Let $\Upsilon(\sigma)=\Psi(\sigma(Q_1),\dots,\sigma(Q_m))$, where $Q_1,\dots,Q_m$ are clopen and $\Psi$ is a Lipschitz function on $[0,1]^m$.
    Such functions determine measures on $\mathcal M$.
    Let $\tau_i=\sigma^{y_i}$ for the functions $y_{i,n}$ from Lemma \ref{lem:matching}.
    By Lemmas \ref{lem:matching} and \ref{lem:compare}, with a constant $K$ which depends only on $\Upsilon$,
    \begin{align*}
        \Big|\int\Upsilon(\sigma_v)\,d\PP-\sum_i\int_{B_{v,i}}\Upsilon(\tau_i)\,d\PP\Big|&\le KN^{-1/2},\\
        \Big|\sum_ep_e\int\Upsilon(\sigma^{U_{g_e}k_{v_e}})\,d\PP-\sum_ep_e\sum_i\int_{U_{g_e}B_{v_e,i}}\Upsilon(\tau_i)\,d\PP\Big|&\le KN^{-1/2} .
    \end{align*}
    The function $\Upsilon(\tau_i)$ does not depend on $\om_o$ and $E_o\1_{B_{v,i}}=\sum_ep_eE_o\1_{U_{g_e}B_{v_e,i}}$.
    So the two sums over $i$ are equal.
    By \eqref{eq:equivariance} the distribution of $\sigma^{U_{g_e}k_{v_e}}$ is $g_e\cL_{v_e}$.
    Since $N$ is arbitrary, the claim follows.
\end{proof}

\begin{lemma}\label{lem:dirac}
    Let $q$ be a probability on $F$ whose support generates a noncyclic subgroup $\La$, and let $\cL$ be a $q$-stationary probability on $\mathcal M$.
    Then $\cL$-almost every measure is a nonnegative multiple of a point mass, and the measure $\kappa=\int\sigma\,d\cL(\sigma)$ on $\dF$ has no atoms.
\end{lemma}

\begin{proof}
    These are standard facts on boundaries of groups, cf. \cite{Fu1973,Ka2000}, and we give the argument for completeness.
    We may assume that $\kappa\ne0$.
    The measure $\kappa$ is $q$-stationary.
    Suppose that it has atoms and let $Z$ be the finite nonempty set of atoms with the largest mass.
    From $\kappa(\{\xi\})=\sum_gq(g)\kappa(\{g^{-1}\xi\})$ we get $g^{-1}Z\subset Z$ for $g\in\supp q$, hence $Z$ is $\La$-invariant.
    A subgroup of finite index in $\La$ fixes a point of $\dF$.
    Stabilizers of points of $\dF$ are cyclic, and a noncyclic free group has no cyclic subgroup of finite index.
    So $\kappa$ has no atoms.

    Let $\gamma_1,\gamma_2,\dots$ be independent with the distribution $q$ and $g_n=\gamma_1\cdots\gamma_n$.
    By stationarity $g_n\cL$ is a martingale with values in the probability measures on the compact space $\mathcal M$.
    So almost surely it converges weakly to a random probability $\cL_\infty$, and $\cL$ is the expectation of $\cL_\infty$.
    Almost surely the lengths $|g_n|$ are unbounded.
    Indeed, fix $u\ne1$ in the support of $q$.
    For each $k$ a block of $k$ copies of $u$ occurs almost surely, by independence on disjoint blocks.
    Its two endpoints have distance $|u^k|$, which tends to infinity since $F$ is torsion free.
    Fix a trajectory with these properties and pass to a subsequence with $|g_n|\to\infty$.
    On a subsequence $g_n$ converges to a point $\xi\in\dF$ and $g_n^{-1}$ to a point $\zeta\in\dF$, in the sense that longer and longer beginnings of the words agree.
    If $\zeta'\in\dF$ and $\zeta'\ne\zeta$, then only a bounded number of letters is cancelled in $g_n\zeta'$, and so $g_n\zeta'\to\xi$ on this subsequence.
    Since $\kappa(\{\zeta\})=0$, the measures $g_n\kappa$ converge to a multiple of the point mass at $\xi$.
    But the limit of $g_n\kappa=\int\sigma\,d(g_n\cL)(\sigma)$ is $\int\sigma\,d\cL_\infty(\sigma)$.
    Hence $\cL_\infty$-almost every $\sigma$ is concentrated at $\xi$.
    Taking the expectation we obtain the assertion for $\cL$.
\end{proof}

\subsection{The end of the proof}
Let $D=\{0<h<1\}$.
By Lemmas \ref{lem:stationary} and \ref{lem:dirac} and \eqref{eq:mass} there is a measurable map $\xi\colon D\to\dF$ such that almost everywhere on $D$
$$
    \sigma=h(1-h)\delta_\xi .
$$
Moreover, the distribution of $\xi$ on $D$ has no atoms, because $h(1-h)>0$ on $D$ and $\kappa=\int_Dh(1-h)\delta_\xi\,d\PP$.
For a clopen set $Q$ let $D_Q=\{\om\in D:\xi(\om)\in Q\}$.

\begin{lemma}\label{lem:comparable}
    Let $Q\subset\dF$ be clopen, $Q'=\dF\setminus Q$, and let $B\subset I$ be finite.
    For almost all triples $(x,x',\zeta)$ with $x,x'\in[0,1]^B$, $x\le x'$ and $\zeta\in[0,1]^{I\setminus B}$, the points $(x,\zeta)$ and $(x',\zeta)$ do not belong one to $D_Q$ and the other to $D_{Q'}$.
\end{lemma}

\begin{proof}
    Let $\theta$ and $\theta'$ be bounded functions of $\om_B$.
    By \eqref{eq:energy}
    $$
        \|M_{Q'}(\theta\1_{D_Q}k_n)\|_2^2\le\langle M_{Q'}(\theta\1_{D_Q}k_n),\theta\1_{D_Q}k_n\rangle\to\int_{D_Q}\theta^2\sigma(Q')\,d\PP=0 .
    $$
    In the same way $M_Q(\theta'\1_{D_{Q'}}k_n)\to0$.
    Let $\alpha_n$ and $\alpha_n'$ be the integrals of $\theta\1_{D_Q}k_n$ and $\theta'\1_{D_{Q'}}k_n$ over the variables $\om_B$.
    This integration commutes with $M_Q$ and $M_{Q'}$, so $M_{Q'}\alpha_n\to0$ and $M_Q\alpha_n'\to0$.
    Therefore
    $$
        \langle\alpha_n,\alpha_n'\rangle=\langle M_{Q'}\alpha_n,\alpha_n'\rangle+\langle\alpha_n,M_Q\alpha_n'\rangle\to0 .
    $$
    This means that the integrals of
    $$
        \theta(x)\theta'(x')\,\1_{D_Q}(x,\zeta)k_n(x,\zeta)\,\1_{D_{Q'}}(x',\zeta)k_n(x',\zeta)
    $$
    over all triples tend to $0$.
    By approximation in $L^1$ the same holds if we replace $\theta(x)\theta'(x')$ by $\1_{\{x\le x'\}}$.
    For $x\le x'$ we have $H_{f_n}(x,\zeta)H_{f_n}(x',\zeta)=H_{f_n}(x,\zeta)$ for almost all triples, and so $k_n(x,\zeta)k_n(x',\zeta)$ converges weakly on this set to
    $$
        h(x,\zeta)\big(1-h(x',\zeta)\big) .
    $$
    This function is positive if both points belong to $D$.
    Hence the set of triples with $x\le x'$, $(x,\zeta)\in D_Q$ and $(x',\zeta)\in D_{Q'}$ is null.
    The other case follows by exchanging $Q$ and $Q'$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:compact}]
    Suppose that $\PP(D)>0$.
    Since $\EE(\1_D\mid\om_A)\to\1_D$ as $A$ increases to $I$, there are a finite set $A$ and a set of positive measure in $[0,1]^A$ on which $\EE(\1_D\mid\om_A)>0.995$.
    By the Lebesgue density theorem there is a cube $W\subset[0,1]^A$ such that $\PP(D\mid\om_A\in W)>0.99$.
    Let $\Om_W=\{\om_A\in W\}$ with the normalized measure $\PP_W$.
    This is again a product of intervals, so \eqref{eq:harris} holds on $\Om_W$.
    The distribution of $\xi$ on $D\cap\Om_W$ has no atoms.
    So there is a clopen set $Q$ such that with $Q'=\dF\setminus Q$
    $$
        \PP_W(D_Q)>0.48,\qquad\PP_W(D_{Q'})>0.48 .
    $$
    Let $B\supset A$ be finite, and consider for $\zeta\in[0,1]^{I\setminus B}$ the sections of $D_Q$, $D_{Q'}$ and $D$ in the box of all $x\in[0,1]^B$ with $x_A\in W$.
    If $B$ increases to $I$, then the normalized measures of these sections converge in $L^2$ to the constants $\PP_W(D_Q)$, $\PP_W(D_{Q'})$ and $\PP_W(D)$, by the convergence of reversed martingales and the zero-one law.
    Hence for some $B$ there is a $\zeta$ for which the sections $X$, $X'$ and $X\cup X'$ have the measures greater than $0.47$, $0.47$ and $0.98$ and the conclusion of Lemma \ref{lem:comparable} holds for almost all pairs $x\le x'$ in the box.

    Let $Y$ be the set of all $x'$ in the box such that the set $\{x\in X:x\le x'\}$ has positive measure.
    The set $Y$ is increasing, and it contains almost all points of $X$ by the Lebesgue density theorem.
    We define $Y'$ in the same way for $X'$.
    By \eqref{eq:harris} the measure of $Y\cap Y'$ is greater than $0.47^2>0.2$.
    But almost no point of $X'$ belongs to $Y$ and almost no point of $X$ belongs to $Y'$.
    Thus $Y\cap Y'$ is almost disjoint from $X\cup X'$ and has the measure less than $0.02$.
    This contradiction shows that $\PP(D)=0$.

    So $h$ is an indicator.
    Since $\|H_{f_n}\|_2^2=\int H_{f_n}\to\int h=\|h\|_2^2$, the weak convergence of $H_{f_n}$ to $h$ is a norm convergence in $L^2(\Om)$.
    Applying $E_o$ we see that $f_n$ converges in norm.
\end{proof}

\section{The action on a countable set}\label{sec:action}

An edge of an action of $F$ on $I$ is a pair $(j,sj)$ with $s\in\{a,b\}$.
For a finite set $E\subset I$ let $\partial E$ be the set of edges with exactly one end in $E$.

\begin{proposition}\label{prop:action}
    There is a faithful transitive action of $F$ on a countably infinite set $I$ with the following properties.
    \begin{enumerate}
        \item[(I1)] Every element of $F$ has only finite cycles in $I$.
        \item[(I2)] $|\partial E|\ge|E|$ for every finite set $E\subset I$.
        \item[(I3)] There are probability measures $m_j$ on $\dF$ with \eqref{eq:boundary}.
        \item[(I4)] For every bijection $\beta\colon E\to E'$ between finite subsets of $I$ there is a $w\in F$ with $wj=\beta(j)$ for all $j\in E$.
        \item[(I5)] There are weights $u_i>0$ with $\sum_{j\sim i}u_j<2\sqrt3\,u_i$ for each $i\in I$, summing over the four neighbours.
    \end{enumerate}
\end{proposition}

By (I4) the action is highly transitive.
Bhattacharjee and MacPherson \cite[Theorem~1.2 and Remark~3.1]{BhMa2003} constructed a faithful transitive action with (I1) and described the possibility of imposing high transitivity.
See also \cite{Ol2015} for much stronger orbit conditions on subgroups.
Here we need (I1) together with the asymptotic equivariance in (I3) and the precise spectral bound supplied by (I5).

\begin{proof}
    We construct an increasing sequence of finite connected graphs $\Gamma$ whose edges are labelled by $a$ and $b$.
    An edge from $i$ to $j$ with the label $s$ is also an edge from $j$ to $i$ with the label $s^{-1}$.
    Each vertex has at most one outgoing edge with a given label $s\in\{a,a^{-1},b,b^{-1}\}$.
    If there is no such edge at $i$, then we say that the place $(i,s)$ is free.
    A word $s_1s_2\cdots s_L$ read along a path from $i$ to $j$ in this order corresponds to the equation $j=s_L\cdots s_1i$.
    We start with one vertex and use two operations.
    \begin{enumerate}
        \item[(A)] Add a new vertex and join it by an edge to a free place.
        \item[(B)] If $(i,s_1)$ and $(j,s_L^{-1})$ are different free places and $s_1\cdots s_L$ is a reduced word, join $i$ and $j$ by a path with this label and with $L-1$ new vertices.
        In the $n$-th operation of this type we require $L\ge n+3$.
    \end{enumerate}

    \textit{Property} (I2).
    On each path added in (B) we mark one edge between two new vertices.
    The marked edges have no common ends, and the graph without the marked edges is a tree.
    Hence a nonempty finite set $E$ of vertices contains at most $|E|-1+\frac12|E|$ edges.
    In particular every $\Gamma$ has free places.
    If we fill all places in the limit, then $|\partial E|\ge4|E|-3|E|+2>|E|$.

    \textit{Property} (I5).
    We give each vertex a positive weight at the time it is added, starting with weight $1$.
    For the current degree $d_i$ we maintain
    \begin{equation}\label{eq:budget}
        \sum_{j\sim i}u_j+(4-d_i)\frac{u_i}{\sqrt3}<2\sqrt3\,u_i .
    \end{equation}
    This holds at the first vertex.
    For any finite collection of operations using distinct free places of the current graph we may choose
    $$
        1/\sqrt3<q<b<1
    $$
    so close to $1/\sqrt3$ that \eqref{eq:budget} still holds at every old vertex when $u_i/\sqrt3$ is replaced by $bu_i$.
    Thus it suffices to give each new neighbour of $i$ weight at most $bu_i$.

    In (A) attach a leaf of weight $qu_i$ at $i$.
    The inequality at the leaf is $u_i+3qu_i/\sqrt3<2\sqrt3\,qu_i$.
    In (B) with endpoints $i,j$ give the internal vertex at distance $l$ along the new path the weight
    $$
        v_l=u_iq^l+u_jq^{L-l}\qquad(1\le l<L).
    $$
    For sufficiently large $L$, $v_1\le bu_i$ and $v_{L-1}\le bu_j$, also when $i=j$.
    At an internal vertex the sum of the two neighbouring weights is at most $(q+q^{-1})v_l$, since using the formula at $0,L$ would only increase the endpoint weights.
    As $q+q^{-1}<4/\sqrt3$, this proves \eqref{eq:budget} there too.
    We may therefore take any sufficiently large length in a prescribed residue class or use a common large length for finitely many paths at once.
    Once all four places at a vertex are filled, its inequality will never change.

    \textit{Property} (I3).
    Choose any $m_j$ for the first vertex.
    In (A) put $m_{si}=sm_i$ for the new vertex $si$.
    In (B) let $i=i_0,i_1,\dots,i_L=j$ be the vertices of the path and $g_l=s_l\cdots s_1$.
    We define
    $$
        m_{i_l}=g_l\Big(\Big(1-\frac lL\Big)m_i+\frac lLg_L^{-1}m_j\Big).
    $$
    This agrees with the given measures for $l=0$ and $l=L$, and $\|m_{i_l}-s_lm_{i_{l-1}}\|\le2/L$.
    So for each $\eps>0$ only finitely many edges have an error greater than $\eps$.
    If $w$ is fixed and $i\to\infty$, then the path from $i$ to $wi$ avoids any finite set of edges, and \eqref{eq:boundary} follows.

    \textit{Property} (I1).
    Let $w$ be a cyclically reduced nonempty word, let $i$ be a vertex of $\Gamma$ and let $(s_l)_{l\in\ZZ}$ be the periodic sequence of letters of $w$ in the order of reading, with the period $d$.
    We complete $\Gamma$ to $\hat\Gamma$ by attaching infinite trees at all free places, so that all places are filled.
    Let $v_0=i$ and $v_l=s_lv_{l-1}$ for $l\in\ZZ$.
    If the pairs $(v_l,l\bmod d)$ are not all different, then $v_{md}=v_0$ for some $m\ge1$, the closed path is cyclically reduced, so it is contained in $\Gamma$, and nothing has to be done.
    Otherwise the path leaves the finite graph $\Gamma$ in both directions, and it cannot return since it is reduced.
    Suppose that the two rays $(v_l)_{l\ge0}$ and $(v_{-l})_{l\ge0}$ have infinitely many common vertices.
    Then there are $l_0,l_1$ with $v_{l_0+r}=v_{l_1-r}$ for all $r\ge0$, and hence $s_{l_0+r+1}=s_{l_1-r}^{-1}$ for all $r\ge0$.
    By periodicity this holds for all $r\in\ZZ$.
    If $l_0+l_1+1$ is even, then we get $s_l=s_l^{-1}$ for some $l$.
    If it is odd, then we get $s_{l+1}=s_l^{-1}$ for some $l$.
    Both are impossible.
    So for large $l$ the vertices $v_l$ and $v_{-l}$ are different leaves of the graph which consists of $\Gamma$ and the path $v_{-l},\dots,v_l$.
    We obtain this graph by the operations (A).
    Then we join $v_l$ to $v_{-l}$ in (B) by a path which continues the periodic sequence.
    Choose its length $L$ sufficiently large for \eqref{eq:budget}, with $L+2l$ divisible by $d$.
    The places which are used are free, because $s_{l+1}\ne s_l^{-1}$ and $s_{-l}^{-1}\ne s_{-l+1}$.
    Now some positive power of the element which corresponds to $w$ fixes $i$, and this remains true in all later graphs.
    Since every element of $F$ is conjugate to a cyclically reduced one, it suffices to do this for all pairs $(i,w)$.

    \textit{Property} (I4).
    Let $\beta\colon E\to E'$ be a bijection between finite sets of vertices of $\Gamma$.
    First we find a reduced word whose paths from all points of $E\cup E'$ in $\hat\Gamma$ end outside of $\Gamma$.
    A path which has left $\Gamma$ stays outside if it is continued in a reduced way, so we can consider the points one after another.
    It suffices to show that every directed edge $e$ of $\hat\Gamma$ is the first edge of a reduced path which leaves $\Gamma$.
    Otherwise the set $R$ of directed edges on reduced paths starting with $e$ is finite.
    With each edge it contains its three reduced continuations.
    Each edge continues exactly three edges, and by counting the pairs we see that all of these belong to $R$ if the edge does.
    It follows that with an edge ending at a vertex $i$ the set $R$ contains all edges which end at $i$ and all edges which start at $i$.
    Since $\hat\Gamma$ is connected and infinite, this is a contradiction.

    Let $s$ be the last letter of the word found in this way and let $s'\notin\{s,s^{-1}\}$.
    We continue the paths by reading $s^Ms'$, where $M$ is greater than the differences between the distances of the end points from $\Gamma$.
    These differences do not change.
    The new end points $y_i$, $i\in E\cup E'$, are different.
    No other path passes through $y_i$.
    Such a path would enter $y_i$ by the same edge, with the letter $s'$, but it reads there the letter $s$, since its end is farther from $\Gamma$ by at least $1$ and at most $M$.
    So if we add all these paths by the operations (A), the points $y_i$ become leaves at which only the place for $s'^{-1}$ is used.
    Let $g$ be the element with $gi=y_i$, and choose a letter $t\notin\{s',s'^{-1}\}$ and a large $L$.
    For each $i\in E$ we join $y_i$ to $y_{\beta(i)}$ in (B) by a path with the label $t^L$.
    Then $g^{-1}t^Lg$ maps $i$ to $\beta(i)$ for all $i\in E$.

    To ensure faithfulness, for each nonempty reduced word create a new leaf whose incoming edge does not force cancellation with the first letter to be read.
    This takes at most two operations (A), since a new leaf has three free places.
    Starting there, read the word using (A) at every step.
    Its endpoints are distinct and remain so.

    Number the vertices as they are created.
    At stage $n$ fill all remaining free places of the first $n$ existing vertices by (A), handle the requests from (I1) for these vertices and words of length at most $n$, and realize all partial bijections between these vertices.
    Also impose faithfulness for words of length at most $n$.
    Each stage is finite and every request is eventually met.
    The limit graph is connected and infinite and defines the required action.
\end{proof}

\section{Proof of the main theorem and remarks}\label{sec:main}

\begin{proof}[Proof of Theorem \ref{thm:main}]
    We take the action of $F$ on $I$ from Proposition \ref{prop:action}, any $o\in I$ and the corresponding set $C$ and isometries $T_w$ from Section \ref{sec:perm}.
    The points $c_j$ are distinct and $T_wc_j=c_{wj}$, so this action too is faithful and $\diam C=\frac12$.

    (a) Let $S\in\cS$ be given by a tree with the label group $\La$, and let $M$ be a nonempty closed convex set with $S(M)\subset M$.
    If $\La$ is cyclic, then $\La o$ is finite by (I1) and Proposition \ref{prop:concave} applies.
    Let $\La$ be noncyclic.
    Choose $f\in M$.
    The contraction $(1-\frac1n)S+\frac1nf$ maps $M$ into itself and has a fixed point $f_n\in M$, and $\|Sf_n-f_n\|_1\le\frac1n$.
    By Proposition \ref{prop:compact} a subsequence converges in norm to some $f_\infty\in M$, and $Sf_\infty=f_\infty$.

    (b), (c) By Proposition \ref{prop:gap} it suffices to show that the operator $N=N_\mu$ on $\ell^2(I)$ has the norm at most $\rho$.
    Then $\|N_{\mu^{*n}}\|=\|N^n\|\le\rho^n$, and (c) holds with the constant function $c=\frac12$.
    Since $N$ is selfadjoint with nonnegative coefficients, it suffices to bound its quadratic form on nonnegative finitely supported vectors.
    By (I5), summing over unoriented edges,
    \begin{align*}
        4\langle N\varphi,\varphi\rangle
        &=2\sum_{\{i,j\}}\varphi(i)\varphi(j)\\
        &\le\sum_{\{i,j\}}\left(\frac{u_j}{u_i}\varphi(i)^2+\frac{u_i}{u_j}\varphi(j)^2\right)
        =\sum_i\frac{\varphi(i)^2}{u_i}\sum_{j\sim i}u_j
        \le2\sqrt3\,\|\varphi\|_2^2 .
    \end{align*}
    No summability condition on $u$ is needed.

    (d) For any injection $\tau\colon I\to I$ put $U_\tau z(\om)=z((\om_{\tau j})_{j\in I})$ and $T_\tau f=E_oU_\tau H_f$.
    The coordinates on the right are still independent and uniform.
    Thus \eqref{eq:lift} holds and we obtain a monoid of isometric embeddings.
    Its representation is faithful since $T_\tau c_j=c_{\tau j}$.
    By (I4) there are $w_n\in F$ such that $w_nj=\tau j$ eventually for each $j$.
    Then $U_{w_n}z\to U_\tau z$ in $L^2(\Om)$ first for functions of finitely many coordinates and then by density for all $z\in L^2(\Om)$.
    Hence $T_{w_n}f\to T_\tau f$ for every $f\in C$.

    Conversely, if a net $T_{w_\alpha}$ converges pointwise in norm, then for every $j$ the points $c_{w_\alpha j}$ are eventually constant, since distinct ones have distance $1/2$.
    The eventual values define an injection $\tau$, and the same density argument identifies the limit with $T_\tau$.
    Taking a permutation with a single infinite cycle gives a surjective isometry without fixed points by Theorem \ref{thm:dictionary}(a).
\end{proof}

\subsection*{Sharpness of the exponential rate}
Let $p_{2n}=\mu^{*2n}(1)$ be the return probability on the free group.
A path of distances from the identity which returns after $2n$ steps is a Dyck path.
Each of the $\binom{2n}n/(n+1)$ such paths has at least $3^n$ lifts, since each step away from the identity has at least three choices.
Using the largest binomial coefficient in $(1+1)^{2n}$ we obtain
$$
    p_{2n}\ge\frac{3^n}{4^{2n}}\frac{\binom{2n}n}{n+1}
    \ge\frac{\rho^{2n}}{(2n+1)(n+1)} .
$$
For any group action on a bounded set the mean displacement after $2n$ steps is at most $(1-p_{2n})$ times the diameter, since the identity does not move any point.
This proves the assertion about (b).

For (c) choose $j\ne o$, $f=c_j$ and $g=1$.
Test the difference from $c$ against $2c_j-1$, a function of absolute value one.
Since $c_i-c$ is orthogonal to $2c_j-1$ for $i\ne j$ and $T_wc_j=c_{wj}$, we obtain
$$
    \Big\|\sum_w\mu^{*2n}(w)T_wc_j-c\Big\|_1
    \ge\frac12\sum_{wj=j}\mu^{*2n}(w)\ge\frac{p_{2n}}2 .
$$
This proves sharpness for the averages in our example.

\begin{remark}\label{rem:cfpp}
    The conditional fixed point property also fails for $C$.
    Let $j\ne o$ and let $\tau$ be a permutation of $I$ which fixes $j$ and has exactly one other cycle, which is infinite.
    Then the function $\1_{\{\om_j>1/2\}}\in C$ is a fixed point of $T_\tau$.
    The closed convex set of all $f\in C$ which do not depend on $\om_j$ is invariant under $T_\tau$, but it contains no fixed point of $T_\tau$.
    By (I4) this map is also a pointwise limit of maps $T_{w_n}$.
\end{remark}

\begin{remark}
    The proof of (a) shows more for noncyclic label groups.
    In this case every sequence of approximate fixed points of $S$ has a norm convergent subsequence, and $\Fix S$ is compact in norm.
    This applies to $\frac12(T_a+T_b)$.
    The construction works in the same way for free groups of any finite rank at least two, with another value of $\rho$.
\end{remark}

\subsection*{Programs}
The directory \texttt{anc} contains a Lean file and a program.
The file \texttt{E010Averages.lean} formalizes six steps in Lean 4 with Mathlib.
It checks the combinatorial statement about periodic words in (I1), the inequality of Lemma \ref{lem:correlation} for finitely many sets, and the last step of Proposition \ref{prop:concave}.
It also checks the inequalities at a new leaf and an internal vertex in (I5), and the quadratic form estimate for finite principal submatrices.
The main theorem is not formalized.
The program \texttt{check\_e010.py} performs the construction of Section \ref{sec:action} for all cyclically reduced words of length at most three at three vertices and for three random partial bijections.
It checks the periods, the tree with the marked edges, the estimate of the boundary for random sets, the errors of the measures and \eqref{eq:budget} in exact arithmetic.
It verifies the bounds on the return probabilities through step 200.
It also tests the formulas of Sections \ref{sec:perm} and \ref{sec:trees} on finite grids.
The proofs do not depend on the program.

\subsection*{Questions}
\begin{enumerate}
    \item Is there an action of $F$ by isometries on a weakly compact convex set without common fixed points such that all maps in the closure of $\cS$ in the topology of pointwise weak convergence have fixed points in all closed convex invariant sets?
    By Theorem \ref{thm:main}(d) our example does not have this property.
    \item Can an amenable group have an action without common fixed points for which every $S\in\cS$ has a fixed point in each closed convex invariant set?
    \item Is assumption \eqref{eq:boundary} needed in Proposition \ref{prop:compact}?
\end{enumerate}

\end{document}